\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{enumitem}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={Tiling the plane with two connected polyominoes is undecidable},
  pdfauthor={Peter Graham}
}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\newtheorem{theorem}{Theorem}
\title{Tiling the plane with two connected polyominoes is undecidable}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove that no algorithm decides, given two connected polyominoes, whether
their copies tile the plane, where copies are placed on the square grid and may
be turned by quarter turns and reflected. One of the two polyominoes can be
fixed: it has 14 cells and the shape of the letter~I. This answers a question
of Demaine and Langerman for this kind of tiling. The proof adapts Stade's
theorem that tiling with one hexagonal stick under matching rules is
undecidable. We replace the stick by a rectangle whose matching rules force its
copies into rows, and then turn the rules into bumps and dents, as Stade and Kim
did for other tiles. The theorem is proved in the proof assistant Lean, where
Berger's theorem on Wang tiles comes from a library whose proof uses compiled
evaluation.

This work has not yet been reviewed by experts. The proofs, the Lean
formalization, the figure and the text were produced by AI models from
OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}

A \emph{polyomino} is a finite nonempty set of cells of the square grid. It is
\emph{connected} if any two of its cells are joined by a path of cells in which
consecutive cells share an edge. A \emph{copy} of a polyomino is its image under
a symmetry of the grid, that is, a translation by an integer vector, possibly
combined with a quarter turn, a half turn or a reflection. Copies of $P$ and $Q$
\emph{tile the plane} if some family of such copies covers every cell exactly
once. The family may contain any number of copies of each of the two, also none.

Golomb~\cite{golomb} showed that no algorithm decides whether a given finite set
of polyominoes tiles the plane, by a reduction from the theorem of
Berger~\cite{berger} on Wang tiles. Ollinger~\cite{ollinger} proved this for sets
of five connected polyominoes. Kim~\cite{kim} and Stade~\cite{stade} reduced the
number to three, and Stade also showed that two polygons are enough. For two
polyominoes undecidability was known if one of them may be
disconnected~\cite{trominoes}, and Demaine and Langerman~\cite{dl} proved it for
one disconnected polyomino. They asked whether undecidability still holds for one
connected polyomino, and likewise for two. We answer the second question for the
tilings defined above.

\begin{theorem}\label{thm:main}
Let $I$ be the polyomino with $14$ cells on the left of Figure~\ref{fig:tiles}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item No algorithm decides, given a connected polyomino $P$, whether copies of
$P$ and $I$ tile the plane.
\item No algorithm decides, given two connected polyominoes $P$ and $Q$,
whether copies of $P$ and $Q$ tile the plane.
\end{enumerate}
\end{theorem}

Part (ii) follows from part (i), because $I$ is connected. Copies of $I$ alone
do not tile the plane, so every tiling in part (i) uses~$P$. The case of one
connected polyomino remains open~\cite{dl}. We do not treat tilings without reflections,
or tilings with copies that are not aligned with the grid.

Stade's tile is a long stick of hexagons with matching rules on its edges. His
argument needs rotations by angles other than multiples of $90^\circ$ and
does not apply to polyominoes~\cite[Section~3.2]{stade}. The main step that we add is a
rectangle with matching rules that takes over the role of his stick. The passage from
matching rules to bumps and dents with one additional small tile is known for
polygons~\cite{stade} and, by a theorem of Kim, for polyominoes and arbitrary
rules between their edges, when tiles may be translated and rotated~\cite[Theorem~2.4]{kim}.
Our rules also depend on whether one of two touching copies is a reflection of the
other, and we give a version of the passage for such rules.

Sections~\ref{sec:rules} and~\ref{sec:poly} outline the proof. They do not state all of the
matching rules or give every argument. The complete proof is the formal one described in
Section~\ref{sec:lean}.

\section{A rectangle with matching rules}\label{sec:rules}

Let $m\ge2$. We consider tilings of the plane by copies of one $2\times2m$
rectangle. Its long sides are called the \emph{back} and the \emph{front}, and
its short sides are the \emph{ends} $e_1$ and $e_2$. Two copies have the same
\emph{hand} if one is carried to the other without a reflection. A
\emph{matching rule} forbids that a given unit edge $a$ of one copy lies on a
given unit edge $b$ of another, for copies of the same hand or for copies of
opposite hands. We use the following rules.
\begin{itemize}[topsep=3pt,itemsep=1pt]
\item An end never touches an end.
\item If two long sides touch, then either they are aligned and are not
both backs, or one is a back and the other a front, the copies have
the same hand, and the shift between them is odd.
\item If a whole end lies on a long side at an even distance from its corners,
then that long side is a back, and the end is $e_2$ if the copies have the
same hand and $e_1$ if not.
\end{itemize}
These rules force rows. Up to a quarter turn, the plane is cut into horizontal
strips of height $2m$, and each strip is a sequence of $2m\times2m$ blocks of
flat copies, with gaps between them that are filled by upright copies. All
contacts between different strips have odd shifts. For these we may add rules
that depend on the shift, and these additional rules carry the information.

Stade computes from a finite set $T$ of Wang tiles a finite list of conditions on
the gaps in such rows, which can be met exactly when $T$ tiles the plane. In
every gap the upright copies with backs to the left stand before those with backs
to the right, and the two numbers of copies express his conditions. So we can
compute from $T$ a number $m$ and a set of matching rules under which the
$2\times2m$ rectangle tiles the plane exactly when $T$ does. This set includes
one more rule: a front may touch a front only if the copies have the same hand. Hence the rules have
the following property, which we need because reflections are allowed.
\begin{equation}\label{eq:mirror}
\text{No unit edge of a copy may lie on the same edge of a copy of opposite hand.}
\end{equation}

\section{From matching rules to a polyomino}\label{sec:poly}

A half of $I$ is a stem of two cells with a bar of five cells. A \emph{bump} on a
straight side is a half of $I$ attached to the side by its stem, and a \emph{dent} is a
half of $I$ removed from it. A bump fits into a dent, and two dents that face
each other leave a hole of the shape of $I$ (Figure~\ref{fig:tiles}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.36cm,y=0.36cm]
\definecolor{tileA}{gray}{0.80}
\definecolor{tileB}{gray}{0.93}
\newcommand{\cell}[3]{\fill[#1] (#2,#3) rectangle ++(1,1);
  \draw[black!35,line width=0.2pt] (#2,#3) rectangle ++(1,1);}
\begin{scope}[shift={(0,0)}]
\foreach \x in {-2,...,2} {\cell{white}{\x}{2}\cell{white}{\x}{-3}}
\foreach \y in {-2,...,1} {\cell{white}{0}{\y}}
\draw[line width=0.9pt] (-2,-3) -- (3,-3) -- (3,-2) -- (1,-2) -- (1,2) -- (3,2) --
  (3,3) -- (-2,3) -- (-2,2) -- (0,2) -- (0,-2) -- (-2,-2) -- cycle;
\node[below] at (0.5,-5.2) {\small the polyomino $I$};
\end{scope}
\begin{scope}[shift={(13,0)}]
\foreach \x in {-5,...,5} {\foreach \y in {-4,...,-1} {\cell{tileA}{\x}{\y}}
  \foreach \y in {0,...,3} {\cell{tileB}{\x}{\y}}}
\foreach \x in {-2,...,2} {\cell{tileA}{\x}{2}}
\cell{tileA}{0}{0}\cell{tileA}{0}{1}
\draw[line width=0.9pt] (-5,0) -- (0,0) -- (0,2) -- (-2,2) -- (-2,3) -- (3,3) --
  (3,2) -- (1,2) -- (1,0) -- (6,0);
\node[below] at (0.5,-5.2) {\small a bump in a dent};
\end{scope}
\begin{scope}[shift={(28,0)}]
\foreach \x in {-5,...,5} {\foreach \y in {-4,...,-1} {\cell{tileA}{\x}{\y}}
  \foreach \y in {0,...,3} {\cell{tileB}{\x}{\y}}}
\foreach \x in {-2,...,2} {\cell{white}{\x}{2}\cell{white}{\x}{-3}}
\foreach \y in {-2,...,1} {\cell{white}{0}{\y}}
\draw[line width=0.9pt] (-2,-3) -- (3,-3) -- (3,-2) -- (1,-2) -- (1,2) -- (3,2) --
  (3,3) -- (-2,3) -- (-2,2) -- (0,2) -- (0,-2) -- (-2,-2) -- cycle;
\draw[line width=0.9pt] (-5,0) -- (0,0) (1,0) -- (6,0);
\node[below] at (0.5,-5.2) {\small two dents, filled by $I$};
\end{scope}
\end{tikzpicture}
\caption{The polyomino $I$, and the two ways in which spots of two copies of $P$
(dark and light) can meet.}
\label{fig:tiles}
\end{figure}

Given a rectangle with matching rules as above, scale it by a large factor and
mark $N$ \emph{spots} on each scaled unit edge, at distances of $20$ cells and
numbered $0,\dots,N-1$ in the direction of a walk around the rectangle. If two
unit edges of copies lie on each other, spot $k$ meets spot $N-1-k$ if the copies
have the same hand, and spot $k$ if they have opposite hands. To each forbidden
contact of edges $a$ and $b$ we assign its own pair of spots $k$ and $N-1-k$. We
put a bump on $a$ at spot $k$, and a bump on $b$ at spot $k$ for opposite hands
and at spot $N-1-k$ for the same hand. All spots without a bump get a dent. The
result is the connected polyomino~$P$. At a forbidden contact two bumps
meet. At an allowed contact no two bumps meet. Indeed, besides the forbidden
contact itself, only an edge lying on its own mirror image could make the two bumps of a pair
meet, and by~\eqref{eq:mirror} such a contact is forbidden.

If the rectangle tiles the plane under its rules, replace each copy by a copy of
$P$ and fill the holes between facing dents by copies of $I$. Conversely, consider a tiling by
copies of $P$ and $I$. It contains a copy of $P$. The main step is the
following local statement: opposite every spot of a copy of $P$ there is a spot
of another copy of $P$, exactly in place, and the two are not both bumps. To see this, one
looks at the cells beside the stem of a bump and at the ends of the bar of a
dent, where the tiles have little room, and checks the finitely many positions
of a tile that covers such a cell. Neighboring spots of a unit edge face the same copy of $P$, so unit
edges face unit edges. It follows that all copies of $P$ are aligned with one coarse grid, and the
rectangles from which they arise tile the plane. No two bumps meet, so the
matching rules hold.

Thus we can compute from $T$ a connected polyomino $P$ such that $T$ tiles the
plane exactly when copies of $P$ and $I$ do. With Berger's theorem this gives
Theorem~\ref{thm:main}.

\section{Formal verification}\label{sec:lean}

Theorem~\ref{thm:main} is proved in Lean~4 with the library Mathlib~\cite{mathlib}.
Parts (i) and (ii) are the theorems \texttt{oneGiven} and \texttt{bothGiven} in the
namespace \texttt{TwoPolyominoes}. The second one says
\begin{quote}\ttfamily\frenchspacing
$\neg\,\exists$ d : List ($\mathbb{N}\times\mathbb{N}$) $\times$ List ($\mathbb{N}\times\mathbb{N}$) $\to$ Bool, Computable d $\wedge$\\
\hspace*{1em}$\forall$ P Q, IsPolyomino P $\to$ IsPolyomino Q $\to$\\
\hspace*{2em}(d (P, Q) = true $\leftrightarrow$ TileThePlane (cells P) (cells Q))
\end{quote}
and in the first one, \texttt{d} takes only the list \texttt{P}, and \texttt{Q} is replaced by $I$. A polyomino is given
as a list of cells with coordinates in $\mathbb{N}$, which is no restriction,
since it can be translated. \texttt{IsPolyomino} says that the list is nonempty
and connected, and \texttt{TileThePlane} is the definition of the introduction.
\texttt{Computable} is Mathlib's notion of a computable function. The function
\texttt{d} has to be correct only for connected polyominoes.

The reduction uses two further libraries. Stade's formalization~\cite{stadelean} contains
the reduction from Wang tiles to conditions on gaps, and the library
\texttt{lean-wang}~\cite{leanwang} contains a proof of Berger's theorem, which is the
following input.
\begin{quote}
\emph{No algorithm decides, given a finite set of Wang tiles, whether it tiles the
plane}~\cite{berger}.
\end{quote}
The theorems \texttt{oneGiven\_of\_wang} and \texttt{bothGiven\_of\_wang} take this statement as a
hypothesis and use only the standard axioms \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}. In \texttt{oneGiven} and
\texttt{bothGiven} the hypothesis is supplied by \texttt{lean-wang}. Its proof
evaluates finite checks by compiled code, so these two theorems also rely on the
Lean compiler. The main steps are the following theorems.
\begin{center}\small
\begin{tabular}{ll}
the rules force rows & \texttt{rows\_forced}\\
Wang tiles and the rectangle with rules & \texttt{SquareStick.reduction}\\
opposite every spot there is a spot & \texttt{Prof.Tl.opposite}\\
two bumps meet exactly at forbidden contacts & \texttt{Grd.bumps\_iff}\\
the rectangle with rules, and $P$ with $I$ & \texttt{Grd.stick\_iff}\\
$P$ is connected, and $T$ tiles exactly when $P$ and $I$ do & \texttt{TwoPoly.poly\_iff}\\
$P$ is computable from $T$ & \texttt{TwoPoly.poly\_computable}
\end{tabular}
\end{center}
In the formal proof every possible contact has its own pair of spots, and those of
allowed contacts are dents, so the polyomino there is larger.
The comparison of the formal definitions with those of the introduction is not
part of the Lean proof. The files and instructions for checking them are at
\begin{center}\small
\url{https://github.com/6/clank-lab/tree/two-polyomino-tiling-v1/results/two-polyomino-tiling}
\end{center}


\begin{thebibliography}{10}
\small\setlength{\itemsep}{0pt}

\bibitem{trominoes}
MIT--ULB CompGeom Group, Z.~Abel, H.~Akitaya, L.~Chung, E.~D. Demaine, J.~Diomidova, D.~Hendrickson,
S.~Langerman, and J.~Lynch,
\emph{Undecidability of tiling with a tromino},
\href{https://arxiv.org/abs/2509.07906}{arXiv:2509.07906}, 2025.

\bibitem{berger}
R.~Berger,
\emph{The undecidability of the domino problem},
Mem. Amer. Math. Soc. \textbf{66} (1966).
\href{https://doi.org/10.1090/memo/0066}{doi:10.1090/memo/0066}.

\bibitem{leanwang}
E.~D. Demaine and S.~Langerman,
\emph{lean-wang}, Lean library, 2026.
\url{https://github.com/edemaine/lean-wang}.

\bibitem{dl}
E.~D. Demaine and S.~Langerman,
\emph{Tiling the plane by a single disconnected polyomino is undecidable},
\href{https://arxiv.org/abs/2612.35666}{arXiv:2612.35666}, 2026.

\bibitem{golomb}
S.~W. Golomb,
\emph{Tiling with sets of polyominoes},
J. Combin. Theory \textbf{9} (1970), no.~1, 60--71.
\href{https://doi.org/10.1016/S0021-9800(70)80055-2}{doi:10.1016/S0021-9800(70)80055-2}.

\bibitem{kim}
Y.~Kim,
\emph{Undecidability of tiling the plane with a set of 5 polyominoes},
\href{https://arxiv.org/abs/2508.10067}{arXiv:2508.10067}, 2025.

\bibitem{mathlib}
The mathlib Community,
\emph{The Lean mathematical library},
Proc. 9th ACM SIGPLAN International Conference on Certified Programs and Proofs
(CPP 2020), ACM, 2020, pp.~367--381.
\href{https://doi.org/10.1145/3372885.3373824}{doi:10.1145/3372885.3373824}.

\bibitem{ollinger}
N.~Ollinger,
\emph{Tiling the plane with a fixed number of polyominoes},
Language and Automata Theory and Applications (LATA 2009),
Lecture Notes in Comput. Sci., vol.~5457, Springer, 2009, pp.~638--647.
\href{https://doi.org/10.1007/978-3-642-00982-2_54}{doi:10.1007/978-3-642-00982-2\_54}.

\bibitem{stade}
J.~Stade,
\emph{Two tiling is undecidable},
\href{https://arxiv.org/abs/2506.11628}{arXiv:2506.11628}, 2025.

\bibitem{stadelean}
J.~Stade,
\emph{Stick tiling in Lean}, Lean library, 2026.
\url{https://github.com/JackStade/stick-tiling-lean}.

\end{thebibliography}
\end{document}